\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH,linktoc=all}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\cx}{\preceq_{\mathrm{cx}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\DeclareMathOperator{\vr}{vr}
\DeclareMathOperator{\ovr}{ovr}
\DeclareMathOperator{\vol}{vol}

\title[Semidefinite lifts and martingale type]{Semidefinite lifts, Minkowski asymmetry,\\and martingale type}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{13 December 2026}
\subjclass[2020]{Primary 90C22, 52A23; Secondary 46B20, 60G42, 81P45}
\keywords{semidefinite lift, Minkowski asymmetry, cross-polytope, positive semidefinite rank, quantum entropy, martingale type, online linear optimization}
\hypersetup{pdftitle={Semidefinite lifts, Minkowski asymmetry, and martingale type}}

\begin{document}
\begin{abstract}
We determine the joint logarithmic dependence of cross-polytope lift size
on distortion $D$ and feasible-set Minkowski asymmetry $a$:
$\log s\asymp\log(1+r)+r/(aD^2)$. The result holds for polyhedral,
real semidefinite, and complex semidefinite lifts, with arbitrary
auxiliary dimension. A sharper entropy bound recovers the exact central
endpoint $s=2^r$.
For weighted real or complex rectangular matrix blocks, a continuous
family of spectral support balls has a polynomial-size lift with exact
least asymmetry
$a_\tau=(q+\sqrt{q^2+4q\tau})/(2\tau)$,
distortion $\sqrt\tau$, and exact martingale type
$M_2^2=q/\tau=a_\tau^2/(a_\tau+1)$, where $q$ is the sum of
the shorter block dimensions. An obstruction $aD^2\ge q$ holds throughout
the independent positive-semidefinite weight representation class.
Every symmetric body with a size-$s$, asymmetry-$a$ semidefinite lift
has a strongly convex entropy regularizer on its polar and
$M_2^2\le2560(a+1)\log s$. This yields online regret, subquotient volume,
and constrained-rounding bounds, including nonsymmetric approximating
images. The converse fails even arbitrarily close to Euclidean space:
for each fixed $\epsilon>0$, some symmetric polytopes between
$(1+\epsilon)^{-1}B_2^n$ and $B_2^n$ require
$\exp(c_\epsilon n)$-size lifts at approximation factor
$1+\epsilon/2$, although their martingale type, dual quadratic
regularizers, and every Banach subquotient remain uniformly Euclidean.
\end{abstract}
\maketitle
{\small\tableofcontents}
\clearpage

\section{Results and context}\label{sec:intro}

A semidefinite lift of a convex body $K$ consists of a spectrahedron $C$ and
an affine map $\pi$ with $\pi(C)=K$. Its size is the side length of the
symmetric or Hermitian matrix in an LMI defining $C$. The feasible set may
have arbitrarily many auxiliary variables and unbounded directions.
We measure its asymmetry about a specified
$z_0\in\relint C$ with $\pi(z_0)=0$ by
\begin{equation}\label{eq:asymmetry}
 -(C-z_0)\subset a(C-z_0),\qquad a\ge1.
\end{equation}
This is Minkowski asymmetry at $z_0$. Central symmetry of $C$ is the case
$a=1$. Equivariance under a group acting on the output is a separate
condition; the distinction matters in comparing with symmetric extension
complexity~\cite{GPT,LiftingSurvey}.

Write $B_1^r$ for the unit ball of $\ell_1^r$. Let
$s_{\mathrm{LP}}(r,D,a)$, $s_{\R}(r,D,a)$ and $s_{\C}(r,D,a)$ be the least
numbers of linear inequalities, real symmetric LMI sizes and complex
Hermitian LMI sizes, respectively, among lifts satisfying
\eqref{eq:asymmetry} and
\begin{equation}\label{eq:sandwich}
 B_1^r\subset \pi(C)\subset D B_1^r,\qquad D\ge1.
\end{equation}
Affine equations do not count toward these sizes. An invertible linear
change in output coordinates is absorbed into $\pi$. The approximating
image in \eqref{eq:sandwich} need not be symmetric.

The following table records the conclusions and their proof locations.
All logarithms are natural except $\log_2$ and the binary entropy $h_2$.
\begin{center}\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}
>{\raggedright\arraybackslash}X
>{\raggedright\arraybackslash}p{.20\textwidth}@{}}
\toprule
Input & Conclusion & Statement and proof\\\midrule
A cross-polytope lift with size $s$, distortion $D$, asymmetry $a$
& $\log_2s\ge rJ(1/(a+1),D)$; hence $\log s\ge r/(2aD^2)$
& Theorem~\ref{thm:entropy-lower}, \proofref{proof:entropy-lower}\\
Prescribed $r,D,a$
& $\log s\asymp\log(1+r)+r/(aD^2)$, also for LP lifts
& Theorem~\ref{main:profile}; Section~\ref{sec:upper}\\
A symmetric target with a size-$s$, asymmetry-$a$ lift
& A strongly convex dual entropy; $M_2^2\le2560(a+1)\log s$
& Theorem~\ref{main:type}; Sections~\ref{sec:entropy}--\ref{sec:renorm}\\
A nonsymmetric approximating image
& $M_2(K)^2\le2560D^2(a+1)\log(2s)$
& Corollary~\ref{cor:approx-type}\\
Every $n$-dimensional subquotient
& $\ovr\le C\min\{\sqrt n,\sqrt{(a+1)\log s}\}$
& Corollary~\ref{cor:volume}\\
Online prediction and binary constraints
& Regret and full square-sum rounding controlled by the lift
& Corollaries~\ref{cor:regret} and~\ref{cor:rounding}\\

Weighted rectangular nuclear blocks; $1\le\tau\le q$
& Polynomial lift: exact asymmetry $a_\tau$; exact distortion $\sqrt\tau$; $M_2^2=q/\tau$
& Theorem~\ref{thm:spectral-support-lift} and Corollary~\ref{cor:spectral-support-type}\\
Independent PSD-weight representations
& Every distortion-$D$, asymmetry-$a$ lift in this class has $aD^2\ge q$
& Proposition~\ref{prop:quadratic-weight-obstruction}\\
Bodies arbitrarily close to the Euclidean ball
& Fixed-accuracy SDP size $\exp(c_\epsilon n)$ despite bounded type and dual regularizers
& Theorem~\ref{thm:near-euclidean-obstruction}\\
\bottomrule
\end{tabularx}
\end{center}

% Programme register: REIS-VOL-26.
\begin{maintheorem}[The joint lift-size profile]\label{main:profile}
There are universal constants $c,C>0$ such that, for every integer $r\ge1$
and all $a,D\ge1$,
\begin{equation}\label{eq:profile}
\begin{split}
 c\left[\log(1+r)+\frac r{aD^2}\right]
 &\le\log s_{\C}(r,D,a)
 \le\log s_{\R}(r,D,a)\\
 &\le\log s_{\mathrm{LP}}(r,D,a)
 \le C\left[\log(1+r)+\frac r{aD^2}\right].
\end{split}
\end{equation}
One may take $c=1/4$. An exact representation has an explicit polyhedral
lift of size
\begin{equation}\label{eq:exact-upper-front}
 s\le m2^{\lceil r/m\rceil},\qquad
 m=\min\left\{r,\left\lfloor\frac{a+1}{2}\right\rfloor\right\},
\end{equation}
while a $D$-approximation has one of size
\begin{equation}\label{eq:approx-upper-front}
 s\le Cr\log(2r)\exp\!\left(\frac{Cr}{aD^2}\right).
\end{equation}
\end{maintheorem}

The theorem is sharp at the level of logarithmic size. It does not
determine exact polynomial prefactors or the least asymmetry at a
prescribed linear size. Polynomial-size exact lifts require
$a=\Omega(r/\log r)$, and the block construction achieves polynomial size
with $a=O(r/\log r)$. With distortion, the corresponding threshold is
$aD^2\asymp r/\log r$, subject to $a,D\ge1$.

For a symmetric convex body $K$, let $\|\cdot\|_K$ be its gauge and
\[
 K^\circ=\{y:\langle y,x\rangle\le1\text{ for every }x\in K\}.
\]
The martingale type-2 constant $M_2(K)$ is the least $M$ for which
\begin{equation}\label{eq:type-def}
 \E\left\|\sum_jd_j\right\|_K^2
 \le M^2\sum_j\E\|d_j\|_K^2
\end{equation}
for every finite sequence of square-integrable martingale differences in
the underlying vector space.

% Programme register: REIS-VOL-27.
\begin{maintheorem}[Entropy and martingale type from a lift]\label{main:type}
Suppose $K=-K$ has a size-$s$ semidefinite lift satisfying
\eqref{eq:asymmetry}. There is an even convex function $F:K^\circ\to\R$,
with $F(0)=0$ and $0\le F\le\log s$, such that
\begin{equation}\label{eq:strong-front}
\begin{split}
 F(\lambda y+(1-\lambda)z)
 \le{}&\lambda F(y)+(1-\lambda)F(z)\\
 &-\frac{\lambda(1-\lambda)}{4(a+1)}
       \|y-z\|_{K^\circ}^2.
\end{split}
\end{equation}
Moreover,
\begin{equation}\label{eq:type-front}
 \boxed{M_2(K)^2\le2560(a+1)\log s.}
\end{equation}
The assertions hold for real symmetric and complex Hermitian lifts,
with unrestricted auxiliary dimension and lineality.
\end{maintheorem}

The dependence on $(a+1)\log s$ is optimal up to universal constants.
Indeed, $M_2(\ell_1^r)^2=r$, while the block lifts above have
$a=2m-1$ and $(a+1)\log s\le5r$ whenever
$r\ge m\log(2m)$; see Corollary~\ref{cor:type-sharp}.
This includes the central case and an unbounded joint range of size
and asymmetry.

The structural correspondence between cone lifts and factorizations of
slack operators is due to Gouveia--Parrilo--Thomas~\cite{GPT}.
The quantum-information interpretation of PSD factorizations and
information lower bounds is established in
\cite{FGPRT,LWW}. We use the random-access entropy argument of
Nayak~\cite{Nayak}, in the form explained by
Gavinsky--Kempe--Regev--de Wolf~\cite[Section~2.3]{GKRDW}.
The new quantitative input is that \eqref{eq:asymmetry} bounds normalized
slack matrices by $(a+1)I$. Their measurement probabilities have a small
common range, which produces a dependence linear in $a$.

The earlier geometric estimate in~\cite{ErcanVolume} bounds outer volume
by $Ca\sqrt{\min\{r,1+\log(1+s/r)\}}$. For cross-polytopes it gives an
asymmetry lower bound of order $\sqrt{r/\log s}$. Theorem~\ref{main:profile}
gives the order $r/\log s$ and supplies matching logarithmic upper bounds.
The exact central endpoint $2^r$, and its weighted nuclear-norm extension,
were established in~\cite{ErcanVolume}. The entropy proof below recovers
that endpoint and provides its quantitative continuation.

\section{Normalized slack matrices and information}\label{sec:lower}

\begin{lemma}[Normalization and attained slack factors]\label{lem:normalize}
After translating $z_0$ to zero, restricting to the affine hull, removing
a common kernel and whitening the constant term, a lift as in
\eqref{eq:asymmetry} has the form
\begin{equation}\label{eq:normal}
 C=\{z\in V:I_t+A(z)\succeq0\},\qquad t\le s,
\end{equation}
where $0$ is strictly feasible. Every $z\in C$ satisfies
\begin{equation}\label{eq:effect-bound}
 -I_t\preceq A(z)\preceq aI_t,\qquad
 0\preceq I_t+A(z)\preceq(a+1)I_t.
\end{equation}
If the image is bounded and
$h(u)=\sup_{x\in\pi(C)}\langle u,x\rangle$, then there is
$F_u\succeq0$ such that
\begin{equation}\label{eq:dual}
 \tr F_u=h(u),\qquad A^*F_u=-\pi^*u,
\end{equation}
and hence
\begin{equation}\label{eq:slack}
 \tr\bigl(F_u[I_t+A(z)]\bigr)=h(u)-\langle u,\pi z\rangle.
\end{equation}
\end{lemma}
\begin{proof}
Write the translated LMI as $L_0+L(z)\succeq0$. If $v\in\ker L_0$,
relative interior gives $L_0\pm\delta L(z)\succeq0$ for sufficiently small
$\delta>0$. Their quadratic forms vanish on $v$, so positivity implies
that both matrices annihilate $v$. Thus every $L(z)$ annihilates $v$.
Remove this common kernel and conjugate by the inverse square root of
the remaining positive definite constant term.

Asymmetry makes $-z/a$ feasible whenever $z$ is feasible. Applying the
normalized LMI to these two points proves \eqref{eq:effect-bound}.
The semidefinite program maximizing $\langle u,\pi z\rangle$ has a
strictly feasible point and finite optimum. Slater strong duality gives
an attained minimizer of
\[
 \min\{\tr F:F\succeq0,\ A^*F=-\pi^*u\},
\]
which proves \eqref{eq:dual} and \eqref{eq:slack}. Feasible boundedness
is unnecessary. A direction in $\ker A$ is a complete feasible line,
and boundedness of the image forces $\pi(\ker A)=0$.
Finite asymmetry makes the normalized matrix image bounded by
\eqref{eq:effect-bound}; any remaining unbounded directions are in
$\ker A$.
\end{proof}

Set
\[
 h_2(u)=-u\log_2u-(1-u)\log_2(1-u),\qquad 0\log_20=0,
\]
and, for $0<t\le1/2$, define
\begin{equation}\label{eq:J}
 J(t,D)=h_2(t)-\tfrac12h_2(t(1-D^{-1}))
                    -\tfrac12h_2(t(1+D^{-1})).
\end{equation}

\begin{theorem}[Binary-entropy lower bound]\label{thm:entropy-lower}
Every size-$s$ lift satisfying \eqref{eq:asymmetry}--\eqref{eq:sandwich}
obeys
\begin{equation}\label{eq:entropy-lower}
 \boxed{\log_2s\ge rJ\!\left(\frac1{a+1},D\right),\qquad
        \log s\ge\frac r{2aD^2}.}
\end{equation}
At $D=1$,
\begin{equation}\label{eq:g}
 \log_2s\ge rg(a),\qquad
 g(a)=h_2\!\left(\frac1{a+1}\right)
       -\frac12h_2\!\left(\frac2{a+1}\right).
\end{equation}
Here $g(1)=1$ and $g(a)\sim1/(a+1)$ as $a\to\infty$.
\end{theorem}
\begin{proof}\label{proof:entropy-lower}
For $\sigma\in\{-1,1\}^r$, put
\[
 h_\sigma=\sup_{x\in\pi(C)}\langle\sigma,x\rangle.
\]
The inclusions give $1\le h_\sigma\le D$. Choose the dual factor
$F_\sigma$ from Lemma~\ref{lem:normalize}; then
$\rho_\sigma=F_\sigma/h_\sigma$ is a density matrix in dimension $t\le s$.

Choose $z_i\in C$ above $e_i$ and put
\[
 \tau=\frac1{a+1},\qquad E_i=\tau[I_t+A(z_i)].
\]
These are effects, $0\preceq E_i\preceq I_t$. Equation~\eqref{eq:slack}
gives
\begin{equation}\label{eq:bit-probability}
 \tr(\rho_\sigma E_i)=\tau(1-\sigma_i/h_\sigma).
\end{equation}
Let $\Sigma$ be uniform on the sign cube, and let $Q$ carry
$\rho_\Sigma$. Conditional on $\Sigma_i=1$, the first measurement
outcome has probability
\[
 p_i=\tau\bigl(1-\E[h_\Sigma^{-1}\mid\Sigma_i=1]\bigr)
 \le\tau(1-D^{-1}).
\]
Conditional on $\Sigma_i=-1$, it has probability
\[
 q_i=\tau\bigl(1+\E[h_\Sigma^{-1}\mid\Sigma_i=-1]\bigr)
 \ge\tau(1+D^{-1}).
\]
Neither symmetry of $h_\sigma$ nor symmetry of the image is required.

For uniform binary input with Bernoulli parameters $p\le q$, the mutual
information is
\[
 \mathcal I(p,q)=h_2((p+q)/2)-\tfrac12h_2(p)-\tfrac12h_2(q).
\]
Since $h_2'$ decreases, $\partial_p\mathcal I\le0$ and
$\partial_q\mathcal I\ge0$. Continuity covers endpoints. Thus the
$i$th measurement reveals at least $J(\tau,D)$ bits about $\Sigma_i$.
The random-access entropy argument~\cite{Nayak,GKRDW} now gives
\begin{align*}
 \log_2s&\ge\log_2t\ge I(\Sigma:Q)\\
 &=\sum_i I(\Sigma_i:Q\mid\Sigma_1,\ldots,\Sigma_{i-1})\\
 &\ge\sum_i I(\Sigma_i:Q)\ge rJ(\tau,D).
\end{align*}
The middle inequality follows from strong subadditivity and independence
of the input bits. The last uses data processing under each binary
measurement.

For the explicit estimate put $\delta=\tau/D$. The function
\[
 -h_2''(u)=\frac1{\log2}\left(\frac1u+\frac1{1-u}\right)
\]
is convex. Symmetric triangular integration yields
\begin{align}
 J(\tau,D)
 &=\frac12\int_{-\delta}^{\delta}
       (\delta-|v|)[-h_2''(\tau+v)]\,dv \notag\\
 &\ge\frac{\delta^2}{2\log2\,\tau(1-\tau)}
  =\frac1{2\log2\,aD^2}. \label{eq:curvature}
\end{align}
Endpoint cases follow by limits. Multiplying by $\log2$ proves the second
inequality. Formula~\eqref{eq:g} and its endpoint follow by substitution.
The expansion $h_2(\tau)-h_2(2\tau)/2=\tau+O(\tau^2)$ gives the asymptotic.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\node[draw=Blue,fill=Blue!5,rounded corners,align=center,
 minimum width=4.25cm,minimum height=1.2cm] (state) at (0,1.4)
 {$\rho_\sigma=F_\sigma/h_\sigma$\\
 $\tr\rho_\sigma=1,\quad 1\le h_\sigma\le D$};
\node[draw=Teal,fill=Teal!5,rounded corners,align=center,
 minimum width=4.25cm,minimum height=1.2cm] (effect) at (0,-.45)
 {$E_i=(I+A(z_i))/(a+1)$\\$0\preceq E_i\preceq I$};
\draw[->,thick,Ink] (state)--node[right,align=left]
 {$\Pr\{1\mid\sigma\}$\\$=\tau(1-\sigma_i/h_\sigma)$}(effect);
\begin{scope}[shift={(3.4,-.5)}]
\node[align=center] at (2,2.6)
 {Conditional outcome probabilities\\example $a=3,\ D=2,\ \tau=1/4$};
\draw[->,Ink] (0,0)--(4.3,0);
\foreach \v/\lab in {0/0,.5/{1/8},1.5/{3/8},4/1}
 {\draw (\v,.06)--(\v,-.06); \node[below] at (\v,-.06) {$\lab$};}
\draw (2,.06)--(2,-.06);
\node[below] at (2,-.47) {$1/2$};
\fill[Teal!25] (0,.75) rectangle (.5,1.02);
\draw[Teal,thick] (0,.75) rectangle (.5,1.02);
\fill[Coral!25] (1.5,1.45) rectangle (2,1.72);
\draw[Coral,thick] (1.5,1.45) rectangle (2,1.72);
\node[anchor=west,Teal] at (.63,.89) {$p_i\le1/8$};
\node[anchor=east,Coral] at (1.4,1.59) {$q_i\ge3/8$};
\draw[dashed,gray] (.5,0)--(.5,.75);
\draw[dashed,gray] (1.5,0)--(1.5,1.45);
\end{scope}
\end{tikzpicture}
\caption{A normalized facet factor is a state, and a lifted coordinate
vector supplies an effect. The support values $h_\sigma$ may vary.
Conditioning on one sign bit puts the two Bernoulli parameters in
separated intervals. Mutual information is minimized at their closest
endpoints, giving the exact function $J$.}
\label{fig:states-effects}
\end{figure}

\begin{lemma}[The ordinary-rank baseline]\label{lem:rank}
Under the same hypotheses, $r+1\le s^2$. For a real symmetric lift,
$r+1\le s(s+1)/2$.
\end{lemma}
\begin{proof}
Choose lifts $z_i^\pm$ above $\pm e_i$. The matrix
\[
 S_{\sigma,(i,\pm)}=h_\sigma\mp\sigma_i
 =\tr\bigl(F_\sigma[I_t+A(z_i^\pm)]\bigr)
\]
has ordinary rank $r+1$. Its column span is generated by the $r$
independent sign-coordinate columns and $h=(h_\sigma)_\sigma$.
The former have zero average, whereas every $h_\sigma\ge1$.
A trace factorization through Hermitian matrices of size $t$ has ordinary
real rank at most $t^2$, or $t(t+1)/2$ for real symmetric matrices.
\end{proof}

Combining Lemma~\ref{lem:rank} and Theorem~\ref{thm:entropy-lower} gives
the lower bound in Theorem~\ref{main:profile}, with $c=1/4$.
At $a=1$ the entropy bound also reads
\[
 \log_2s\ge r\left[1-h_2\!\left(\frac{D-1}{2D}\right)\right].
\]
It retains the near-exact exponential rate as $D\downarrow1$.

\section{Upper constructions and exact asymmetry}\label{sec:upper}

\begin{lemma}[Gluing symmetric blocks]\label{lem:gluing}
Let $P_j\subset\R^{b_j}$ be symmetric convex bodies with homogeneous LMI
descriptions
\[
 x_j\in\tau_jP_j
 \quad\Longleftrightarrow\quad
 \tau_jI_{n_j}+A_j(x_j)\succeq0,
\]
where the inequalities force $\tau_j\ge0$. Then
\begin{equation}\label{eq:block-lift}
 C=\left\{(x,\tau):x_j\in\tau_jP_j,\ 
                    \sum_{j=1}^m\tau_j=1\right\}
\end{equation}
is a lift of size $\sum_jn_j$ of
\[
 L=\{x:\sum_j\|x_j\|_{P_j}\le1\}.
\]
Its asymmetry about $z_0=(0,1/m,\ldots,1/m)$ is exactly $2m-1$.
This is the least asymmetry among relative-interior points over zero.
\end{lemma}
\begin{proof}
The projection follows by distributing any unused budget in the
inequalities $\tau_j\ge\|x_j\|_{P_j}$. The LMI is the direct sum of the
block LMIs, with the one affine equation.

For $(x,\tau)\in C$, put $q_j=\|x_j\|_{P_j}\le\tau_j\le1$.
Reflection and scaling about $z_0$ give
\[
 x_j'=-x_j/a,\qquad
 \tau_j'=\frac{1+1/a}{m}-\frac{\tau_j}{a}.
\]
The resulting point is feasible exactly when
\[
 \frac{a+1}{m}\ge\tau_j+q_j\qquad(j=1,\ldots,m).
\]
The right side is at most two, so $a=2m-1$ suffices.
A point with all budget and unit norm in one block forces this value.
At an arbitrary point $(0,\tau^0)$ over zero, the same tests give
\[
 a\ge\max_j(2/\tau_j^0-1)\ge2m-1.
\]
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\begin{scope}[x=2cm,y=3cm]
\fill[Teal!7] (-1,1)--(1,1)--(0,0)--cycle;
\draw[Teal,thick] (-1,1)--(1,1)--(0,0)--cycle;
\draw[->,gray] (-1.12,0)--(1.18,0) node[right] {$x_1$};
\draw[->,gray] (0,-.05)--(0,1.12) node[above] {$\tau_1$};
\coordinate (o) at (0,.333333);
\coordinate (v) at (1,1);
\coordinate (w) at (-.2,.2);
\draw[thick,Blue] (w)--(v);
\fill[Coral] (o) circle (.025);
\fill[Blue] (v) circle (.025);
\fill[Teal] (w) circle (.025);
\node[anchor=west] at (.07,.30) {$z_0:\ \tau_1=1/3$};
\node[anchor=south east] at (.97,1.02) {$v=(1,1)$};
\node[anchor=north east,align=right] at (-.22,.19)
 {$z_0-(v-z_0)/5$\\$=(-1/5,1/5)$};
\node[align=center] at (0,1.40) {One radial block of a three-block lift};
\end{scope}
\begin{scope}[shift={(4.0,.15)}]
\node[draw=Blue,fill=Blue!5,rounded corners,align=center,
 text width=5.0cm] at (1.1,2.65)
 {Balanced coordinate blocks\\
 $b_j\le\lceil r/m\rceil,\quad \sum_jb_j=r$};
\node[draw=Teal,fill=Teal!5,rounded corners,align=center,
 text width=5.0cm] at (1.1,1.25)
 {$x_j\in\tau_j B_1^{b_j},\quad \sum_j\tau_j=1$\\[3pt]
 LMI size $\displaystyle\sum_j2^{b_j}$};
\draw[->,thick] (1.1,2.13)--(1.1,1.79);
\node[align=center] at (1.1,-.25)
 {$a=2m-1$\\[3pt]
 $s\le m\,2^{\lceil r/m\rceil}$};
\draw[->,thick] (1.1,.67)--(1.1,.18);
\end{scope}
\end{tikzpicture}
\caption{The budget variables create a controlled asymmetry.
For three blocks, the displayed one-block radial section has center
height $1/3$. Reflecting a unit-budget boundary point requires a
factor five. The same calculation gives $2m-1$ for $m$ blocks and
is independent of the internal block dimensions.}
\label{fig:gluing}
\end{figure}

\begin{proposition}[Exact upper bound]\label{prop:exact-upper}
For every $1\le m\le r$, $B_1^r$ has a polyhedral lift of size
$m2^{\lceil r/m\rceil}$ and asymmetry $2m-1$ at a point over zero.
\end{proposition}
\begin{proof}
Partition the coordinates into balanced nonempty blocks.
For $P_j=B_1^{b_j}$, use the $2^{b_j}$ inequalities
\[
 \tau_j-\langle\epsilon,x_j\rangle\ge0,
 \qquad \epsilon\in\{-1,1\}^{b_j}.
\]
Their $\ell_1$ sum is $B_1^r$. Apply Lemma~\ref{lem:gluing}.
\end{proof}

We include the central approximation input from~\cite{ErcanVolume} to
make the approximate upper bound self-contained.
\begin{lemma}[A central polyhedral approximation]\label{lem:central-approx}
For every integer $b\ge1$ and $D\ge1$, there is a symmetric polyhedral
body $P$ with
\[
 B_1^b\subset P\subset DB_1^b
\]
and at most
\begin{equation}\label{eq:central-approx}
 Cb\log(2b)\exp(Cb/D^2)
\end{equation}
facets.
\end{lemma}
\begin{proof}
For $1\le D<8$, the exact $2^b$-facet description suffices after
increasing the universal constant. Suppose $8\le D<\sqrt b$ and set
$h=\lceil16b/D^2\rceil$. Partition $[b]$ into $h$ blocks of size at most
$2b/h$. A Rademacher sum on a nonzero block, with variance $v^2$, has
fourth moment at most $3v^4$. Paley--Zygmund and symmetry give
\[
 \Pr\left\{\sum_{i\in I}\epsilon_i x_i\ge v/\sqrt2\right\}\ge1/24.
\]
For a zero block the probability is one. On the intersection of these
independent events,
\[
 \sum_i\epsilon_ix_i
 \ge\frac1{\sqrt2}\sum_I\|x_I\|_2
 \ge\frac12\sqrt{h/b}\,\|x\|_1
 \ge\frac2D\|x\|_1.
\]
Thus the event has probability at least $24^{-h}$, uniformly for each
fixed $x$. An $\ell_1$-metric $1/D$-net of the $\ell_1$ unit sphere has
at most $(1+2D)^b$ points. Choosing
\[
 N=\left\lceil24^h\bigl(b\log(1+2D)+1\bigr)\right\rceil
\]
independent sign vectors and taking a union bound gives a choice with
inner product at least $2/D$ at every net point. Since each functional
has $\ell_1$ dual norm one, the maximum absolute inner product is at
least $1/D$ on the whole sphere. The body cut out by these $2N$
inequalities has the stated inclusion and count.

For $D\ge\sqrt b$, take a power of two $N$ with $b\le N<2b$ and $b$
columns of the $N\times N$ Walsh--Hadamard matrix. The resulting sign
matrix $H$ satisfies
\[
 H^TH=NI_b,\qquad
 \|x\|_2\le\|Hx\|_\infty\le\|x\|_1.
\]
The body $\{\|Hx\|_\infty\le1\}$ has fewer than $4b$ inequalities and
lies between $B_1^b$ and $\sqrt b B_1^b$. The case $b=1$ is the interval.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main:profile}]
Choose
$m=\min\{r,\lfloor(a+1)/2\rfloor\}$ and balanced block sizes $b_j$.
Proposition~\ref{prop:exact-upper} gives \eqref{eq:exact-upper-front}.
For approximation, apply Lemma~\ref{lem:central-approx} in each block
and then Lemma~\ref{lem:gluing}. The image still lies between $B_1^r$
and $DB_1^r$.

If $a<2r-1$, then $m\ge(a+1)/4$ and $\max_jb_j\le Cr/a$.
Summing \eqref{eq:central-approx} gives \eqref{eq:approx-upper-front}.
If $a\ge2r-1$, take $m=r$ and the exact size-$2r$ simplex lift.
Finally $\log\log(2r)\le C\log(1+r)$, so taking logarithms proves the
upper bound in \eqref{eq:profile}. The lower bound was proved in
Section~\ref{sec:lower}.
\end{proof}

\section{Subquotients and matrix norm balls}\label{sec:matrix}

\begin{corollary}[An intrinsic subquotient obstruction]\label{cor:l1-subquotient}
Suppose a symmetric body $K$ has a size-$s$, asymmetry-$a$ lift.
If an $r$-dimensional Banach subquotient of the space with unit ball $K$
has Banach--Mazur distance at most $D$ from $\ell_1^r$, then
\[
 \log s\ge r/(2aD^2).
\]
If the lift approximates $K$ within distortion $D_0$, replace $D$ by
$D_0D$.
\end{corollary}
\begin{proof}
Intersect the lift with the inverse image of the required output
subspace, then compose the image map with the quotient.
The section passes through the designated relative-interior point,
and \eqref{eq:asymmetry} is preserved. After a linear coordinate
change and a scaling, the output lies between $B_1^r$ and $DB_1^r$.
Apply Theorem~\ref{thm:entropy-lower}.
\end{proof}

\begin{corollary}[Weighted nuclear-norm balls]\label{cor:nuclear}
Let
\[
 Z=\bigoplus_{j=1}^{\ell}M_{d_j}(\R),\qquad
 \|z\|_Z=\sum_jw_j\|z_j\|_*,\qquad
 k=\sum_jd_j,\quad w_j>0.
\]
Every size-$s$, asymmetry-$a$, $D$-approximate lift of $B_Z$ satisfies
\[
 \log_2s\ge kJ(1/(a+1),D),\qquad
 \log s\ge k/(2aD^2).
\]
There is an ordinary size-$2k$ lift with least asymmetry $2k-1$.
At $a=D=1$ the minimum size is $2^k$.
\end{corollary}
\begin{proof}
Absorb the weights by blockwise rescaling. The real diagonal section is
$B_1^k$, so the lower bounds follow by restricting the output.
The ordinary lift is
\begin{equation}\label{eq:nuclear-lift}
 \bigoplus_j
 \begin{pmatrix}X_j&z_j\\z_j^T&Y_j\end{pmatrix}\succeq0,
 \qquad \sum_j(\tr X_j+\tr Y_j)=2.
\end{equation}
The nuclear-norm variational identity proves the projection assertion;
unused trace is added to a diagonal block. This is the standard
lift~\cite[Example~1.5]{SPW}.

Its scalar center is $I_{2k}/k$. Every feasible matrix is positive
semidefinite of trace two and is therefore at most $2I$. Reflection
about that center proves asymmetry $2k-1$.
At any interior center, the least eigenvalue is at most $1/k$.
A trace-two rank-one matrix in the corresponding block forces
asymmetry at least $2k-1$.

For the central upper endpoint,
\cite[Theorems~1.1--1.2]{SPW} gives two size-$2^{d_j-1}$ pencils,
one for the polar of $\mathrm{SO}(d_j)$ and the other for its reflected
component. Their block diagonal sum is a size-$2^{d_j}$ pencil $L_j$
for the nuclear-norm ball, with
$\lambda_{\max}(L_j(z_j))=\|z_j\|_*$.
Their Kronecker sum has size $2^k$ and largest eigenvalue
$\sum_j\|z_j\|_*$. Its feasible set is $B_Z$ itself.
\end{proof}

\begin{corollary}[Schatten balls]\label{cor:Schatten}
For $1\le p\le2$, a size-$s$, asymmetry-$a$, $D$-approximate lift of
a rectangular Schatten $p$-ball with shorter side $k$ satisfies
\[
 \log s\ge \frac{k^{2/p-1}}{2aD^2}.
\]
The assertion also holds for weighted $\ell_p$ sums of rectangular
blocks, with $k$ the sum of their shorter sides.
\end{corollary}
\begin{proof}
The real diagonal section, after rescaling weights, is $B_p^k$.
Use
$B_1^k\subset B_p^k\subset k^{1-1/p}B_1^k$
in Theorem~\ref{thm:entropy-lower}.
\end{proof}

\section{A strongly convex entropy on the polar}\label{sec:entropy}

\begin{lemma}[The dual density slice]\label{lem:dual-slice}
For a symmetric body $K$ with a normalized lift
\eqref{eq:normal}--\eqref{eq:asymmetry}, there is a compact convex slice
$\mathcal R$ of the $t$-dimensional density matrices and a linear map
$T$ with
\[
 T(\mathcal R)=K^\circ.
\]
For every $x\in K$, an effect $E_x$ satisfies
\begin{equation}\label{eq:polar-prob}
 \tr(\rho E_x)=\frac{1-(T\rho)(x)}{a+1}
 \in[0,2/(a+1)]\qquad(\rho\in\mathcal R).
\end{equation}
\end{lemma}
\begin{proof}
Pass to the pencil image $E=A(V)\subset\Herm_t$; the image map is
well-defined there because $\pi(\ker A)=0$.
The space $E$ contains no nonzero PSD matrix, since $I+uM$ would
otherwise be feasible for all $u>0$, contradicting
\eqref{eq:effect-bound}. Strictly separate $E$ from the compact set of
PSD matrices of trace one. The separating functional vanishes on $E$
and is strictly positive on that set. It is therefore a positive
definite matrix, which we normalize to a density matrix $\rho_0$.

Set
\[
 \mathcal R=\{\rho\succeq0:\tr\rho=1,\
        \tr\rho M=0\text{ for every }M\in\ker\pi\}.
\]
Define $(T\rho)(\pi M)=-\tr\rho M$. This is well-defined, and
$\tr\rho(I+M)\ge0$ for feasible $M$ proves $T\rho\in K^\circ$.

Conversely, for $y\in K^\circ$, strong duality gives $G_y\succeq0$ with
$\tr G_y=h_K(y)\le1$ and $-\tr G_yM=y(\pi M)$ for all $M\in E$.
Then
\[
 G_y+(1-h_K(y))\rho_0\in\mathcal R
\]
maps to $y$. This padding uses the same matrix dimension.

For $x\in K$, choose a lift $M_x\in E$ and set
$E_x=(I+M_x)/(a+1)$. Equation~\eqref{eq:effect-bound} makes it an
effect, and the definition of $T$ gives \eqref{eq:polar-prob}.
\end{proof}

\begin{theorem}[The entropy regularizer]\label{thm:regularizer}
The function asserted in \eqref{eq:strong-front} exists.
\end{theorem}
\begin{proof}\label{proof:regularizer}
Quantum relative entropy is monotone under a binary measurement
\cite{Lindblad}. For Bernoulli parameters $p,q\le2/(a+1)$, the second
derivative of negative binary entropy in natural units is
$1/[u(1-u)]\ge(a+1)/2$ on the interval joining them. Hence
\[
 D(\operatorname{Bern}(p)\Vert\operatorname{Bern}(q))
 \ge\frac{a+1}{4}(p-q)^2.
\]
Limits cover endpoints, including infinite relative entropy.
Applying the measurement in Lemma~\ref{lem:dual-slice} and taking a
supremum over $x\in K$ gives
\begin{equation}\label{eq:relative-entropy}
 D(\rho\Vert\sigma)
 \ge\frac{\|T\rho-T\sigma\|_{K^\circ}^2}{4(a+1)}.
\end{equation}
Here $D(\rho\Vert\sigma)=\tr\rho(\log\rho-\log\sigma)$ with the usual
support convention.

Define the fiber minimum
\[
 F_0(y)=\min\{\tr\rho\log\rho:\rho\in\mathcal R,\ T\rho=y\}.
\]
Compactness gives minimizers and lower semicontinuity; the range lies in
$[-\log s,0]$. If $\rho,\sigma$ minimize the fibers of $y,z$ and
$\tau=\lambda\rho+(1-\lambda)\sigma$, then
\begin{align*}
 &\lambda\tr\rho\log\rho+(1-\lambda)\tr\sigma\log\sigma-\tr\tau\log\tau\\
 &\qquad=\lambda D(\rho\Vert\tau)+(1-\lambda)D(\sigma\Vert\tau)\\
 &\qquad\ge
 \frac{\lambda(1-\lambda)}{4(a+1)}\|y-z\|_{K^\circ}^2.
\end{align*}
The mixture is feasible for the intermediate fiber, so this proves
\eqref{eq:strong-front} for $F_0$. Finally set
\[
 F(y)=\tfrac12[F_0(y)+F_0(-y)]-F_0(0).
\]
This is even, convex, nonnegative, zero at zero, bounded above by
$\log s$, and has the same strong-convexity constant.
\end{proof}

\begin{corollary}[Online linear optimization]\label{cor:regret}
For decisions $y_t\in K^\circ$ and losses $g_t$ in the primal space,
the entropy regularizer gives, for every $\eta>0$ and $y\in K^\circ$,
\begin{equation}\label{eq:regret}
 \sum_{t=1}^N\langle g_t,y_t-y\rangle
 \le\eta\log s+\frac{a+1}{\eta}\sum_{t=1}^N\|g_t\|_K^2.
\end{equation}
With the energy bound available for tuning, the right side is
$2\sqrt{(a+1)\log s\sum_t\|g_t\|_K^2}$.
\end{corollary}
\begin{proof}
Put
$f_\eta(x)=\sup_{y\in K^\circ}\{\langle x,y\rangle-\eta F(y)\}$.
It satisfies $f_\eta(0)=0$ and
$\|x\|_K-\eta\log s\le f_\eta(x)\le\|x\|_K$.
Strong convexity gives
\begin{equation}\label{eq:conjugate-smooth}
 f_\eta(x+h)\le f_\eta(x)+
 \langle\nabla f_\eta(x),h\rangle+
 \frac{a+1}{\eta}\|h\|_K^2.
\end{equation}
Indeed, apply the strong-convexity inequality at the maximizing point
and maximize the resulting linear term minus a quadratic in the dual
norm. Choose
$y_t=\nabla f_\eta(-\sum_{j<t}g_j)$ and telescope
\eqref{eq:conjugate-smooth}. The comparison with the competitor gives
\eqref{eq:regret}.
\end{proof}

The same telescoping argument for martingale differences yields
\[
 \E\left\|\sum_jd_j\right\|_K
 \le2\sqrt{(a+1)\log s\sum_j\E\|d_j\|_K^2}.
\]
The next section proves the stronger $L^2$ statement, including the
renorming step. The finite-dimensional entropy minimization is a convex
problem on an explicit density slice; no polynomial bit-complexity
claim is needed here.

\section{An explicit renorming and martingale type}\label{sec:renorm}

\begin{proof}[Proof of Theorem~\ref{main:type}]\label{proof:type}
The entropy assertion is Theorem~\ref{thm:regularizer}. Write
\[
 B=K^\circ,\qquad L=\log s,\qquad \mu=\frac1{2(a+1)}.
\]
On $B$ set
\[
 G(y)=F(y)+4L\|y\|_B^2,\qquad B_0=\{y\in B:G(y)\le L\}.
\]
This is a symmetric convex body. Convexity and $F(0)=0$ imply
$F(y)\le L\|y\|_B$, so
\begin{equation}\label{eq:renorm-inclusions}
 \tfrac14 B\subset B_0\subset\tfrac12 B.
\end{equation}
Every subgradient of $F$ on $(3/4)B$ has dual norm at most $4L$,
because $0\le F\le L$ on $B$. The added norm square is $6L$-Lipschitz
there. Thus $G$ is $10L$-Lipschitz on $(3/4)B$.

Let $N$ be the gauge of $B_0$. For $u,v\in B_0$, strong convexity gives
\[
 G((u+v)/2)\le L-\frac\mu8\|u-v\|_B^2.
\]
For a nonzero midpoint $w$, its radial boundary point $w/N(w)$ has
$G=L$ and $B$-norm at most $1/2$. Therefore
\[
 \frac\mu8\|u-v\|_B^2
 \le L-G(w)\le5L(1-N(w)).
\]
Since $N\le4\|\cdot\|_B$,
\begin{equation}\label{eq:N-midpoint}
 N((u+v)/2)\le1-\kappa N(u-v)^2,
 \qquad \kappa=\frac{\mu}{640L}.
\end{equation}
The zero midpoint satisfies the same inequality. Indeed strong
convexity and $F\le L$ imply $\mu\le2L$, so in particular
$\kappa\le1/4$.

We record the passage to arbitrary radii. Write
$u=\alpha u_0$, $v=\beta v_0$, where $N(u_0)=N(v_0)=1$ and
$\alpha\ge\beta>0$. With $d=N(u_0-v_0)$, convexity and
\eqref{eq:N-midpoint} imply
\[
 N((u+v)/2)\le(\alpha+\beta)/2-\kappa\beta d^2.
\]
The right side is nonnegative and $\kappa d^2\le1$. Squaring and
subtracting from $(\alpha^2+\beta^2)/2$ leaves at least
\[
 \frac{(\alpha-\beta)^2}{4}+\kappa\beta^2d^2
 \ge\frac\kappa2\bigl((\alpha-\beta)+\beta d\bigr)^2
 \ge\frac\kappa2N(u-v)^2.
\]
The case $\beta=0$ is immediate. Dyadic interpolation shows that
$N^2/2$ is $2\kappa$-strongly convex with respect to $N$.

Its Fenchel conjugate is $N_*^2/2$, so
\[
 \frac12N_*(x+h)^2\le\frac12N_*(x)^2+
 \langle\nabla(N_*^2/2)(x),h\rangle+
 \frac1{4\kappa}N_*(h)^2.
\]
For partial martingale sums, conditional expectation annihilates the
linear term. Hence
\[
 \E N_*\!\left(\sum_jd_j\right)^2
 \le\frac1{2\kappa}\sum_j\E N_*(d_j)^2.
\]
Taking polars in \eqref{eq:renorm-inclusions} gives
$\|x\|_K/4\le N_*(x)\le\|x\|_K/2$. Consequently
\[
 \E\left\|\sum_jd_j\right\|_K^2
 \le\frac2\kappa\sum_j\E\|d_j\|_K^2
 =2560(a+1)L\sum_j\E\|d_j\|_K^2,
\]
which proves \eqref{eq:type-front}.
\end{proof}

\begin{corollary}[Sharpness in a joint range]\label{cor:type-sharp}
For every pair of integers $1\le m\le r$ with
$r\ge m\log(2m)$, the space $\ell_1^r$ has a polyhedral lift with
asymmetry $a=2m-1$ and size $s$ such that
\[
 M_2(\ell_1^r)^2=r,
 \qquad
 (a+1)\log s\le5r.
\]
Consequently the dependence on $(a+1)\log s$ in
Theorem~\ref{main:type} is sharp up to universal constants throughout
this family.
\end{corollary}
\begin{proof}
For martingale differences in $\R^r$, the inequalities
$\|x\|_2\le\|x\|_1\le\sqrt r\,\|x\|_2$ and Hilbert-space
orthogonality give $M_2(\ell_1^r)^2\le r$.
The differences $d_i=\epsilon_i e_i$, with independent uniform signs,
give the reverse inequality because
$\|\sum_{i=1}^r d_i\|_1^2=r^2$ and
$\sum_{i=1}^r\E\|d_i\|_1^2=r$.
Proposition~\ref{prop:exact-upper} gives the stated lift with
$s\le m2^{\lceil r/m\rceil}$. Hence
\[
 (a+1)\log s
 \le2m\log m+2(r+m)\log2
 \le(2+4\log2)r<5r,
\]
where the second inequality uses $m\log m\le r$ and $m\le r$.
\end{proof}

\section{Approximation, volume, and constrained rounding}\label{sec:consequences}

\begin{corollary}[Nonsymmetric approximating images]\label{cor:approx-type}
Suppose a size-$s$, asymmetry-$a$ lift has image $L$ with
$K\subset L\subset DK$, where $K=-K$. Then
\begin{equation}\label{eq:approx-type}
 M_2(K)^2\le2560D^2(a+1)\log(2s).
\end{equation}
\end{corollary}
\begin{proof}
On two copies of the lift impose $\pi z_1=-\pi z_2$.
The resulting size-$2s$ lift has the same asymmetry bound and image
$L\cap(-L)$. Its center remains relative interior. Since
$K\subset L\cap(-L)\subset DK$, apply Theorem~\ref{main:type} and the
norm comparison in \eqref{eq:type-def}.
\end{proof}

This is an obstruction for every symmetric target, stated through a
Banach-space invariant. For $1\le p\le2$,
$M_2(\ell_p^r)^2=r^{2/p-1}$: Euclidean comparison gives the upper bound
and the differences $\epsilon_i e_i$ give the lower bound. For a
weighted $\ell_p$ sum of rectangular Schatten blocks the same identity
holds with $r$ replaced by the sum of shorter sides. The diagonal
subspace gives the lower bound; comparison with the weighted
Hilbert--Schmidt norm gives the upper bound.

\begin{corollary}[Every subquotient inherits a volume bound]\label{cor:volume}
Every real $n$-dimensional Banach subquotient $X$ of a symmetric body
with a size-$s$, asymmetry-$a$ lift satisfies
\begin{equation}\label{eq:volume}
 \vr(B_{X^*})\le\ovr(B_X)
 \le C\min\{\sqrt n,\sqrt{(a+1)\log s}\}.
\end{equation}
Combining with~\cite{ErcanVolume} also gives
\begin{equation}\label{eq:combined-volume}
 \ovr(B_X)\le C\min\left\{\sqrt n,\
 a\sqrt{1+\log(1+s/n)},\
 \sqrt{(a+1)\log s}\right\}.
\end{equation}
\end{corollary}
\begin{proof}
A subquotient inherits a lift by taking an inverse-image linear section
and composing with a quotient. Size and asymmetry are preserved.
Put $B_X$ in L\"owner position. There are contacts
$u_i\in B_X\cap S^{n-1}$ and weights $c_i>0$ with
$\sum_i c_i u_i u_i^T=I_n$, hence $\sum_i c_i=n$.
For independent standard Gaussians, $G=\sum_i\sqrt{c_i}g_i u_i$ is
standard in $\R^n$. The type inequality gives
$\E\|G\|_X^2\le M_2(X)^2n$, so
\[
 \gamma_n(2M_2(X)\sqrt n B_X)\ge3/4.
\]
The maximum Gaussian density implies
$\vol(B_X)^{1/n}\ge c/(M_2(X)\sqrt n)$.
Comparison with $\vol(B_2^n)$ gives $\ovr(B_X)\le CM_2(X)$.
Use Theorem~\ref{main:type}, John's bound $\sqrt n$, and the symmetric
Blaschke--Santal\'o inequality. The previous volume theorem supplies
the middle branch of \eqref{eq:combined-volume}.
\end{proof}

We state explicitly how the type bound enters full rounding. Let
$P\subset[0,1]^N$ have binary vertices and assume
\[
 \dim\operatorname{span}(F'-F')\ge\beta|J(F')|
 \quad\text{for every face }F',\qquad0<\beta\le1,
\]
where $J(F')$ is its set of varying coordinates. Fix $x\in P$, its
minimal face $F$, $H=\operatorname{span}(F-F)$, $m=|J(F)|$, and a map
$T:H\to Y$ of rank $q>0$. Choose an extension
$A:\R^{J(F)}\to Y$ and define
\[
 d_k(A)=\max_{|S|=k}\vol_k\{u:\|A_Su\|_Y\le1\}^{-1/k}.
\]
An unbounded preimage has infinite volume and contributes zero.
Put $\delta=\beta/8192$, $s_0=\lceil2/\delta\rceil$, and
\[
 a_A(v)=
 \begin{cases}
 d_1(A),&v<s_0,\\
 d_{\lceil\delta v\rceil}(A),&v\ge s_0.
 \end{cases}
\]
Let $m_*=\min\{m,\lceil2q/\beta\rceil\}$, take the positive thresholds
$s_j=\lfloor2^{-j}m_*\rfloor$, append zero, and set
\[
 \omega_j(A)=\max_{s_{j+1}<v\le s_j}a_A(v),\qquad
 W_2(A;m_*)=\left(\sum_j\omega_j(A)^2\right)^{1/2}.
\]

\begin{corollary}[Full rounding for semidefinite target norms]\label{cor:rounding}
Suppose the unit ball of $Y$ has a size-$s$, asymmetry-$a$ lift
approximating it within distortion $D$, with a possibly nonsymmetric
image. In the preceding setting there is a vertex law $X\in F$ with
$\E X=x$ and
\begin{equation}\label{eq:rounding}
 \|T(X-x)\|_Y\le
 Ce^{C/\beta}D\sqrt{(a+1)\log(2s)}\,W_2(A;m_*)
\end{equation}
at every outcome. The same law has
$X-x\cx C\beta^{-1/2}G_H$ and the entropy, quantum-information, and
source-relative matrix-function comparisons in
\cite[Theorem B]{ErcanArbitrary}.
\end{corollary}
\begin{proof}
Apply the full section-profile rounding theorem
\cite[Theorem B]{ErcanArbitrary} with $p=2$, then substitute
\eqref{eq:approx-type}. The substitution changes only its target
type constant, so all assertions remain on the same law.
\end{proof}

Here $G_H$ is standard Gaussian in the Euclidean space $H$, and
$\cx$ denotes convex order. In particular, all constraints tight at
$x$ remain tight because the output lies in $F$.
Corollary~\ref{cor:rounding} is a sufficient geometric criterion for full
rounding; it does not assert a converse characterization.

% Insert before \section{Further questions} in the lift manuscript.
% Append representation_bib.tex inside the existing thebibliography.
% This file uses only macros and theorem environments already in that manuscript.
% The later question about the full nuclear-ball profile should retain its
% logarithmic gap and cite Corollary \ref{cor:full-nuclear-approximation}.

\section{Full matrix approximations and spectral support norms}
\label{sec:spectral-support-lifts}

The diagonal section used in Corollary~\ref{cor:nuclear} gives a lower
bound for full matrix balls. We now construct approximating lifts on the
whole matrix space and determine the least Minkowski asymmetry of their
feasible sets. The projected bodies are the spectral \(k\)-support norm
balls of McDonald, Pontil and Stamos~\cite{MPS2014,MPS2016}, together with
their continuous and block versions. Their quadratic variational
description is established. The calculation below concerns the exact
asymmetry, its relation to martingale type, and the resulting
representation parameters.

Let \(\mathbb F\) be \(\R\) or \(\C\), and set
\begin{equation}\label{eq:matrix-block-space}
 Z=\bigoplus_{j=1}^{\ell}M_{d_j,m_j}(\mathbb F),
 \qquad d_j\le m_j,\qquad
 \|X\|_Z=\sum_{j=1}^{\ell}w_j\|X_j\|_*,
 \qquad w_j>0.
\end{equation}
Here \(\|\cdot\|_*\) is the nuclear norm. Define
\[
 q=\sum_jd_j,\qquad N=\sum_jd_jm_j,\qquad A_j=w_jX_j.
\]
We work in the \(A\)-coordinates when writing the lift. This invertible
change of coordinates absorbs the weights without affecting lift size,
asymmetry, or martingale type. The weighted Hilbert--Schmidt norm is
\[
 \|X\|_F^2=\sum_jw_j^2\|X_j\|_{\mathrm{HS}}^2
         =\sum_j\|A_j\|_{\mathrm{HS}}^2,
\]
and \(B_F\) denotes its unit ball.

For \(1\le\tau\le q\), let \(W_j\) be symmetric or Hermitian variables and
put
\[
 \mathcal W=\bigoplus_{j=1}^{\ell}(I_{m_j}\otimes W_j),
 \qquad
 v=\bigoplus_{j=1}^{\ell}\operatorname{vec}(A_j),
\]
where vectorization is by columns. Consider the spectrahedron
\begin{equation}\label{eq:spectral-support-lift}
 \mathcal C_\tau=
 \left\{(A,W):
 \begin{pmatrix}\mathcal W&v\\v^*&1\end{pmatrix}\succeq0,\quad
 W_j\preceq I_{d_j}\ \ (1\le j\le\ell),\quad
 \sum_j\tr W_j\le\tau
 \right\}.
\end{equation}
The first constraint already implies \(W_j\succeq0\). The direct sum of
the displayed constraints is an LMI of size
\begin{equation}\label{eq:spectral-support-size}
 s=N+q+2.
\end{equation}
Let \(\mathcal K_\tau\) be the image of \(\mathcal C_\tau\) in \(X\)-space.

\begin{theorem}[Image and exact asymmetry]\label{thm:spectral-support-lift}
For every real \(1\le\tau\le q\), the set \(\mathcal K_\tau\) is a
symmetric convex body and
\begin{equation}\label{eq:spectral-support-sandwich}
 B_Z\subset\mathcal K_\tau\subset\sqrt{\tau}\,B_Z.
\end{equation}
The outer factor is attained. Moreover,
\(\mathcal K_1=B_Z\), \(\mathcal K_q=B_F\), and the least Minkowski
asymmetry of the whole feasible set \(\mathcal C_\tau\), over all centers,
is
\begin{equation}\label{eq:spectral-support-asymmetry}
 a_\tau=\frac{q+\sqrt{q^2+4q\tau}}{2\tau}.
\end{equation}
This value is attained at the relative-interior point
\[
 A_j=0,\qquad W_j=a_\tau^{-1}I_{d_j}.
\]
In particular,
\begin{equation}\label{eq:spectral-support-parameter-identity}
 a_\tau^2\tau=q(a_\tau+1),
 \qquad q<a_\tau\tau<q+\tau.
\end{equation}
The assertions hold for real and complex matrices.
\end{theorem}

\begin{proof}
The singular Schur complement shows that
\eqref{eq:spectral-support-lift} is equivalent to the existence of
matrices \(V_j\) such that
\begin{equation}\label{eq:spectral-support-factorization}
 A_j=W_j^{1/2}V_j,\qquad
 \sum_j\|V_j\|_{\mathrm{HS}}^2\le1,\qquad
 0\preceq W_j\preceq I,\qquad
 \sum_j\tr W_j\le\tau.
\end{equation}
For example, take \(V_j=W_j^{\dagger/2}A_j\), where
\(\dagger\) denotes the Moore--Penrose inverse. The positive semidefinite
block imposes the required range inclusion and the inequality
\(\sum_j\tr(A_j^*W_j^\dagger A_j)\le1\).
The nuclear-norm ideal inequality and Cauchy--Schwarz give
\[
 \sum_j\|A_j\|_*
 \le\sum_j\|W_j^{1/2}\|_{\mathrm{HS}}\|V_j\|_{\mathrm{HS}}
 \le
 \left(\sum_j\tr W_j\right)^{1/2}
 \left(\sum_j\|V_j\|_{\mathrm{HS}}^2\right)^{1/2}
 \le\sqrt{\tau}.
\]
This proves the outer inclusion in
\eqref{eq:spectral-support-sandwich}.

If \(\sum_j\|A_j\|_*\le1\), choose
\(W_j=(A_jA_j^*)^{1/2}\). Each \(W_j\preceq I\), their traces sum to at
most one, and
\[
 \sum_j\tr(A_j^*W_j^\dagger A_j)=\sum_j\|A_j\|_*\le1.
\]
Thus \(B_Z\subset\mathcal K_\tau\). Replacing \(A\) by \(-A\) preserves
feasibility, so the image is symmetric. The lift is compact because
\(0\preceq W_j\preceq I\) and
\eqref{eq:spectral-support-factorization} bounds \(A\). Its image is a
convex body because it contains \(B_Z\).

The choice
\[
 W_j=\frac{\tau}{q}I_{d_j},\qquad
 A_j=\frac{\sqrt{\tau}}q[\,I_{d_j}\ \ 0\,]
\]
has quadratic energy one and total nuclear norm \(\sqrt{\tau}\), which
proves sharpness. At \(\tau=q\), the choice \(W_j=I\) yields all of
\(B_F\). Conversely,
\eqref{eq:spectral-support-factorization} gives
\(\sum_j\|A_j\|_{\mathrm{HS}}^2\le1\), so
\(\mathcal K_q=B_F\).

For the asymmetry upper bound, write \(a=a_\tau\) and let
\(W_{0,j}=I/a\). Since \(a>1\), \(q/a<\tau\), and the large positive
semidefinite block is positive definite at \(A=0\), this is an interior
point. Reflection and contraction about it send a feasible pair to
\begin{equation}\label{eq:spectral-support-reflection}
 A'_j=-\frac1a A_j,\qquad
 W'_j=\frac{a+1}{a^2}I-\frac1a W_j.
\end{equation}
The identity \(q(a+1)=a^2\tau\) gives
\[
 W'_j\preceq\frac{\tau}{q}I\preceq I,\qquad
 \sum_j\tr W'_j\le\frac{q(a+1)}{a^2}=\tau.
\]
The original block condition is \(\mathcal W-vv^*\succeq0\).
Writing \(\mathcal W'\) for the repeated-block matrix associated with
\(W'\), we obtain
\begin{equation}\label{eq:spectral-support-reflected-psd}
 a^2\mathcal W'-vv^*
 =(a+1)(I-\mathcal W)+(\mathcal W-vv^*)\succeq0.
\end{equation}
This is exactly the remaining reflected block condition. Hence the
asymmetry at \((0,W_0)\) is at most \(a_\tau\).

For the lower bound, first consider a center \((0,W_0)\) with
asymmetry at most \(a\). Fix a block \(j\) and unit vectors
\(u\in\mathbb F^{d_j}\), \(e\in\mathbb F^{m_j}\). Since \(\tau\ge1\),
the point with
\[
 A_j=ue^*,\qquad W_j=uu^*,
 \qquad A_i=W_i=0\quad(i\ne j)
\]
is feasible. Apply the reflected positive semidefinite constraint in
the column direction \(e\). It gives
\[
 \frac{a+1}{a}W_{0,j}-\frac1a uu^*
 \succeq\frac1{a^2}uu^*.
\]
Therefore \(aW_{0,j}\succeq uu^*\) for every unit \(u\), and consequently
\[
 W_{0,j}\succeq\frac1a I,\qquad
 \sum_j\tr W_{0,j}\ge\frac qa.
\]
Reflection of the feasible point \((A,W)=(0,0)\) must also satisfy the
trace constraint. Thus
\[
 \frac{a+1}{a}\sum_j\tr W_{0,j}\le\tau,
 \qquad q(a+1)\le a^2\tau.
\]
The positive root of the last inequality is \(a_\tau\).

Finally, the map \((A,W)\mapsto(-A,W)\) preserves the feasible set.
For a convex set \(C\), its centers with asymmetry at most \(a\) form
the convex set
\[
 \bigcap_{z\in C}\frac{z+aC}{a+1}.
\]
If \((A_0,W_0)\) is such a center, averaging it with
\((-A_0,W_0)\) produces a center \((0,W_0)\) with the same bound.
The preceding lower bound therefore applies to every center.
The last inequalities in
\eqref{eq:spectral-support-parameter-identity} follow from
\(a_\tau\tau=q+q/a_\tau\) and \(q/a_\tau<\tau\).
\end{proof}

\subsection{The projected norm and its exact martingale type}

For an integer \(k\in[1,q]\), formula
\eqref{eq:spectral-support-factorization} gives, in the \(A\)-coordinates,
\begin{equation}\label{eq:spectral-support-dual}
 h_{\mathcal K_k}(Y)^2
 =\max_{\substack{0\preceq W_j\preceq I\\
                  \sum_j\tr W_j\le k}}
       \sum_j\tr(W_jY_jY_j^*).
\end{equation}
Here the pairing is the real part of the Hilbert--Schmidt pairing in
the complex case. To prove the formula, first maximize over the matrices
\(V_j\) in \eqref{eq:spectral-support-factorization}. Diagonalizing the
positive matrices \(Y_jY_j^*\) then shows that the maximum is the sum of
the \(k\) largest squared singular values across all blocks. It is also
the squared support function of
\[
 \conv\left\{X:\ \sum_j\rank X_j\le k,\quad
                       \sum_jw_j^2\|X_j\|_{\mathrm{HS}}^2\le1\right\}.
\]
Thus this convex hull is \(\mathcal K_k\). In the single-block case it is
the spectral \(k\)-support norm ball
\cite[Proposition~18]{MPS2016}. For nonintegral \(\tau\), the maximum in
\eqref{eq:spectral-support-dual} uses the \(\lfloor\tau\rfloor\) largest
squared singular values and the fraction
\(\tau-\lfloor\tau\rfloor\) of the next one. This is a limiting case of
the spectral box-norm variational formulation
\cite[Sections~6.1--6.2]{MPS2016}.

\begin{corollary}[Exact martingale type]\label{cor:spectral-support-type}
For every real \(1\le\tau\le q\),
\begin{equation}\label{eq:spectral-support-type}
 M_2(\mathcal K_\tau)^2=\frac q\tau
                    =\frac{a_\tau^2}{a_\tau+1}.
\end{equation}
\end{corollary}

\begin{proof}
The bound \(W_j\preceq I\) in
\eqref{eq:spectral-support-factorization}, and then the uniform feasible
choice \(W_j=(\tau/q)I\), give
\[
 \sqrt{\frac{\tau}{q}}\,B_F
 \subset\mathcal K_\tau\subset B_F.
\]
The corresponding norm inequalities have the directions
\begin{equation}\label{eq:spectral-support-norm-comparison}
 \|X\|_F\le\|X\|_{\mathcal K_\tau}
          \le\sqrt{\frac q\tau}\,\|X\|_F.
\end{equation}
For any square-integrable martingale difference sequence \((d_t)\),
Hilbert-space orthogonality therefore gives
\[
 \E\left\|\sum_t d_t\right\|_{\mathcal K_\tau}^2
 \le\frac q\tau\,\E\left\|\sum_t d_t\right\|_F^2
 =\frac q\tau\sum_t\E\|d_t\|_F^2
 \le\frac q\tau\sum_t\E\|d_t\|_{\mathcal K_\tau}^2.
\]
This proves the upper bound.

For the lower bound, in each block take its \(d_j\) diagonal matrix
units, divided by \(w_j\), and multiply all \(q\) units by independent
Rademacher signs. Each resulting martingale difference has
\(\mathcal K_\tau\)-norm one: its nuclear and weighted
Hilbert--Schmidt norms both equal one, so the assertion follows from
\(B_Z\subset\mathcal K_\tau\subset B_F\).
Every signed sum \(S\) has \(\|S\|_Z=q\) and
\(\|S\|_F=\sqrt q\). The outer inclusion in
\eqref{eq:spectral-support-sandwich} and
\eqref{eq:spectral-support-norm-comparison} now give
\[
 \frac q{\sqrt\tau}
 \le\|S\|_{\mathcal K_\tau}
 \le\sqrt{\frac q\tau}\sqrt q
 =\frac q{\sqrt\tau}.
\]
The ratio of its squared norm to the sum of the squared increment norms
is \(q/\tau\). The identity with \(a_\tau\) follows from
\eqref{eq:spectral-support-parameter-identity}.
\end{proof}

\begin{corollary}[Full nuclear-ball approximation]
\label{cor:full-nuclear-approximation}
For every \(1\le D\le\sqrt q\), the unit ball in
\eqref{eq:matrix-block-space} has a \(D\)-approximate real or complex
semidefinite lift of size \(N+q+2\) whose least feasible-set asymmetry is
\begin{equation}\label{eq:full-nuclear-approximation}
 a_D=\frac{q+\sqrt{q^2+4qD^2}}{2D^2}
     <\frac q{D^2}+1.
\end{equation}
The approximating image has \(M_2^2=q/D^2\).
\end{corollary}

\begin{proof}
Use \(\tau=D^2\) in
Theorem~\ref{thm:spectral-support-lift} and
Corollary~\ref{cor:spectral-support-type}.
\end{proof}

At \(D=1\) the image is the full weighted nuclear-norm ball. At
\(D=\sqrt q\) it is a Hilbert ball, for which a direct central
representation gives asymmetry one. For a single \(d\times d\) block,
Corollary~\ref{cor:nuclear} gives the necessary bound
\(\log s\ge d/(2aD^2)\), whereas
\eqref{eq:full-nuclear-approximation} gives polynomial size once
\(aD^2\) is of order \(d\). The remaining polynomial-size threshold lies
between orders \(d/\log d\) and \(d\). The next proposition shows that
the logarithmic improvement requires leaving a broad class of
quadratic variational representations.

\begin{proposition}[Independent positive semidefinite weights]
\label{prop:quadratic-weight-obstruction}
Let \(\mathcal D\) be a convex domain of tuples of positive semidefinite
matrices \(W_j\), independent of \(A\), and consider the convex lift
\begin{equation}\label{eq:quadratic-weight-lift}
 \mathcal C=
 \left\{(A,W):W\in\mathcal D,\quad
 \begin{pmatrix}\mathcal W&\operatorname{vec}(A)\\
                 \operatorname{vec}(A)^*&1\end{pmatrix}\succeq0
 \right\}.
\end{equation}
Here \(\operatorname{vec}(A)\) is the concatenation over all blocks.
Suppose its image \(L\) obeys
\(B_Z\subset L\subset D B_Z\) and its asymmetry about a point
\((0,W_0)\) is at most \(a\). Then
\begin{equation}\label{eq:quadratic-weight-obstruction}
 aD^2\ge q.
\end{equation}
This conclusion requires neither \(W_j\preceq I\) nor
\(0\in\mathcal D\).
\end{proposition}

\begin{proof}
Fix a block \(j\) and unit vectors \(u,e\). The rank-one nuclear atom
with \(A_j=ue^*\) and other blocks zero has some feasible weight \(W\),
because \(B_Z\subset L\). Its positive semidefinite constraint gives
\(W_j\succeq uu^*\). Reflection about \((0,W_0)\) gives
\[
 a(a+1)W_{0,j}\succeq aW_j+uu^*
                    \succeq(a+1)uu^*.
\]
As \(u\) varies, this implies \(W_{0,j}\succeq I/a\). Hence
\[
 T:=\sum_j\tr W_{0,j}\ge\frac qa.
\]
Keeping the weight equal to \(W_0\), take
\[
 A_j=\frac{W_{0,j}[\,I_{d_j}\ \ 0\,]}{\sqrt T}.
\]
Its Schur-complement energy is
\[
 \sum_j\tr(A_j^*W_{0,j}^\dagger A_j)
 =\frac1T\sum_j\tr W_{0,j}=1,
\]
so it is feasible. Its total nuclear norm equals \(\sqrt T\).
The inclusion \(L\subset D B_Z\) implies \(T\le D^2\), proving
\eqref{eq:quadratic-weight-obstruction}.
\end{proof}

The bound also applies to a center away from the output origin:
the symmetry \((A,W)\mapsto(-A,W)\) and the convexity of the admissible
center set move it to a center over zero without increasing asymmetry.
For the family \(\mathcal C_\tau\), the product \(a_\tau D^2\) lies
strictly between \(q\) and \(q+\tau\), so the construction attains the
lower bound for this class within a factor smaller than two.

\section{Approximate lifts of nearly Euclidean bodies}
\label{sec:near-euclidean-obstruction}

The entropy and martingale-type estimates give necessary conditions
for small lifts with controlled asymmetry. The following construction
shows why their converse requires additional representation data.
Uniform control of martingale type, a strongly convex dual regularizer,
and the geometry of every Banach subquotient is compatible with
exponential semidefinite complexity at a fixed relative accuracy.

The proof uses the normalized parameter-packing method of Averkov,
Kaibel and Weltge~\cite{AKW2018}. Their bounded-section argument extends
to the finite witnesses required for approximation. We include that
extension and the compact-image version of the packing estimate.
Classical lower bounds for approximation by projections of polytopes
were established by Litvak, Rudelson and Tomczak-Jaegermann
\cite{LRT2014}, answering a question of Barvinok and
Veomett~\cite{BarvinokVeomett}. The theorem below applies to arbitrary
semidefinite lifts and permits the target body to be arbitrarily close
to a Euclidean ball.

\begin{lemma}[Bounded sections retaining finite witnesses]
\label{lem:finite-witness-section}
Let \(C\) be a nonempty closed convex set in a finite-dimensional real
affine space, let \(\pi\) be an affine map with bounded image
\(\pi(C)\), and let \(F\subset\pi(C)\) be finite. There is an affine
subspace \(H\) such that \(C\cap H\) is compact and
\begin{equation}\label{eq:finite-witness-section}
 F\subset\pi(C\cap H)\subset\pi(C).
\end{equation}
\end{lemma}

\begin{proof}
By adding one image point if necessary, assume \(F\ne\varnothing\).
We induct on the affine dimension. The assertion is immediate if \(C\)
is bounded. Otherwise its recession cone contains a nonzero direction
\(u\). Indeed, normalize a sequence of unbounded displacements from a
fixed point of \(C\), pass to a convergent subsequence of unit vectors,
and use convexity and closedness. Boundedness of \(\pi(C)\) forces
the linear part of \(\pi\) to annihilate \(u\).

For each \(f\in F\), choose \(z_f\in C\) with \(\pi(z_f)=f\).
Every ray \(z_f+t u\), \(t\ge0\), lies in \(C\).
A hyperplane perpendicular to \(u\), taken sufficiently far in the
positive \(u\)-direction, meets every one of these finitely many rays.
Intersecting \(C\) with this hyperplane retains all the chosen outputs
and reduces the affine dimension. Apply the induction hypothesis in
that hyperplane.
\end{proof}

For spectrahedra this operation adds only affine equations, so it
does not increase the LMI size. In
\cite[Lemma~2]{AKW2018}, the witnesses are the vertices of a polytope
and preserve its entire projected image. The finite-witness statement
above also applies when an approximating image is not a polytope.

\begin{lemma}[Packing compact spectrahedral images]
\label{lem:compact-image-packing}
Let \(\mathcal F\) be a finite family of compact convex sets with
nonempty interior in \(\R^n\). Suppose each member has a bounded
spectrahedral lift of real symmetric or complex Hermitian size at
most \(s\), each lies in \(R B_2^n\), and distinct members have
Euclidean Hausdorff distance at least \(\delta>0\). Then
\begin{equation}\label{eq:compact-image-packing}
 |\mathcal F|
 \le s^2
 \left(1+\frac{6Rs^4}{\delta}\right)^{s^4+ns^2+n}.
\end{equation}
\end{lemma}

\begin{proof}
Eliminate affine equations in each bounded lift and pass to its
relative affine hull, of dimension \(h\). A maximum-volume inscribed
ellipsoid gives affine coordinates in which its feasible set \(Q\)
satisfies
\[
 B_2^h\subset Q\subset h B_2^h.
\]
Remove the common kernel of the LMI at the origin and whiten its
positive definite constant term. Padding by constant identity blocks
if necessary yields a description
\begin{equation}\label{eq:normalized-compact-lift}
 Q=\{z:I_s+A(z)\succeq0\},\qquad
 L=\{Tz+b:z\in Q\}.
\end{equation}
Here \(A\) is a real linear map into symmetric or Hermitian matrices.
It is injective, since otherwise \(Q\) would contain a line. Therefore
\(h\le s^2\), using real parameter dimension \(s^2\) also in the
complex case. Nonempty interior of \(L\) gives \(h\ge n\ge1\).
The inclusion \(\pm B_2^h\subset Q\) gives \(\|A\|\le1\).
The inclusion \(L\subset R B_2^n\) gives
\(\|T\|\le R\) and \(\|b\|_2\le R\). The norm of \(A\) is the
operator norm from Euclidean space to matrix operator norm; that of
\(T\) is the Euclidean operator norm.

For two descriptions with the same \(h\), define the norm distance
\[
 d_*((A,T,b),(A',T',b'))
 =Rh^2\|A-A'\|+h\|T-T'\|+\|b-b'\|_2.
\]
Their image Hausdorff distance is at most \(d_*\). To see this, for
\(z\in Q\) set
\[
 \lambda=(1+h\|A-A'\|)^{-1},\qquad z'=\lambda z.
\]
Because \(\|z\|_2\le h\), we have
\[
 \begin{split}
 I_s+A'(z')
 &=\lambda(I_s+A(z))+(1-\lambda)I_s
                       +\lambda(A'-A)z\\
 &\succeq0.
 \end{split}
\]
Thus \(z'\in Q'\), and
\[
 \begin{split}
 \|Tz+b-T'z'-b'\|_2
 &\le h\|T-T'\|+Rh(1-\lambda)+\|b-b'\|_2\\
 &\le h\|T-T'\|+Rh^2\|A-A'\|+\|b-b'\|_2.
 \end{split}
\]
Interchanging the two descriptions proves the Hausdorff estimate.

The real vector space of triples \((A,T,b)\) has dimension at most
\(hs^2+nh+n\). Every normalized triple lies in its \(d_*\)-ball of
radius
\[
 R(h^2+h+1)\le3Rh^2.
\]
The triples selected for distinct images are \(\delta\)-separated.
The elementary volume packing estimate therefore bounds their number,
for a fixed \(h\), by
\[
 \left(1+\frac{6Rh^2}{\delta}\right)^{hs^2+nh+n}.
\]
Summing over \(1\le h\le s^2\) proves
\eqref{eq:compact-image-packing}.
\end{proof}

\begin{theorem}[Fixed-accuracy obstruction near Euclidean space]
\label{thm:near-euclidean-obstruction}
For every fixed \(0<\epsilon<1\), there are constants
\(c_\epsilon>0\) and \(n_\epsilon\) such that, for every
\(n\ge n_\epsilon\), there is a symmetric polytope \(K\subset\R^n\)
with
\begin{equation}\label{eq:near-euclidean-sandwich}
 \frac1{1+\epsilon}B_2^n\subset K\subset B_2^n
\end{equation}
for which every real or complex semidefinite lift with image \(L\)
satisfying
\begin{equation}\label{eq:near-euclidean-approximation}
 K\subset L\subset(1+\epsilon/2)K
\end{equation}
has size at least \(\exp(c_\epsilon n)\).
The auxiliary dimension, the symmetry of \(L\), and the asymmetry and
boundedness of the feasible set are unrestricted.

Nevertheless, \(M_2(K)\le1+\epsilon\), and every Banach subquotient
\(Y\) of \((\R^n,\|\cdot\|_K)\) is at Banach--Mazur distance at most
\(1+\epsilon\) from Euclidean space. In particular,
\[
 \ovr(Y)\le1+\epsilon,\qquad
 \vr(Y^*)\le1+\epsilon.
\]
On \(K^\circ\), the function
\(F(y)=\|y\|_2^2/2\) is \(1\)-strongly convex with respect to
\(\|\cdot\|_{K^\circ}\) and obeys
\[
 0\le F(y)\le\frac{(1+\epsilon)^2}{2}.
\]
\end{theorem}

\begin{proof}
Put
\[
 r_0=\frac1{1+\epsilon},\qquad
 r_1=\frac1{1+3\epsilon/4},\qquad
 D=1+\epsilon/2,\qquad
 \delta=1-Dr_1>0.
\]
Choose a symmetric polytope \(P_0\) with
\[
 r_0B_2^n\subset P_0\subset r_1B_2^n.
\]
For example, take the convex hull of a sufficiently fine finite
antipodal net on \(r_1S^{n-1}\).

There are \(N\ge\exp(c_0n)\) unit vectors
\(u_1,\ldots,u_N\), where \(c_0>0\) depends only on \(\epsilon\), such
that
\begin{equation}\label{eq:near-euclidean-code}
 |\langle u_i,u_j\rangle|\le r_1\qquad(i\ne j).
\end{equation}
For a direct proof, choose independent uniform sign vectors divided
by \(\sqrt n\). For each pair,
\[
 \Pr\{|\langle u_i,u_j\rangle|>r_1\}
 \le2\exp(-nr_1^2/2).
\]
Take \(N=\lfloor\exp(nr_1^2/8)\rfloor\). A union bound proves the
existence of \eqref{eq:near-euclidean-code} for all sufficiently
large \(n\).

For each \(S\subset[N]\), define
\[
 K_S=\conv\left(P_0\cup\{\pm u_i:i\in S\}\right).
\]
Every \(K_S\) satisfies \eqref{eq:near-euclidean-sandwich}. If \(i\in S\),
then \(h_{K_S}(u_i)=1\). If \(i\notin S\), then
\eqref{eq:near-euclidean-code} and \(P_0\subset r_1B_2^n\) give
\(h_{K_S}(u_i)\le r_1\).

Suppose that every \(K_S\) admits an approximating lift of size at
most \(s\), with image \(L_S\) obeying
\eqref{eq:near-euclidean-approximation}. For each such lift, select
witnesses above all included points \(\pm u_i\) and above
\(\pm r_0e_j\), \(1\le j\le n\). Apply
Lemma~\ref{lem:finite-witness-section} to its feasible set. The
resulting compact image \(L'_S\) retains these points, has a bounded
lift of size at most \(s\), and satisfies
\[
 L'_S\subset L_S\subset D K_S\subset D B_2^n.
\]
Each \(L'_S\) has nonempty interior because it contains
\(\conv\{\pm r_0e_j:1\le j\le n\}\).

If \(S\ne T\), choose \(i\) in their symmetric difference and
interchange \(S,T\) if necessary so that \(i\in S\setminus T\). Then
\[
 h_{L'_S}(u_i)\ge1,\qquad
 h_{L'_T}(u_i)\le h_{L_T}(u_i)
                \le D h_{K_T}(u_i)\le Dr_1.
\]
Thus their Hausdorff distance is at least \(\delta\). Applying
Lemma~\ref{lem:compact-image-packing} to these \(2^N\) images gives
\begin{equation}\label{eq:near-euclidean-counting}
 N\log2
 \le2\log s+
 (s^4+ns^2+n)\log(1+6Ds^4/\delta).
\end{equation}
Their common full-dimensional set of witnesses gives \(n\le h\le s^2\)
for every normalized bounded lift, so
\(s^4+ns^2+n\le3s^4\).
For fixed \(\epsilon\), the right-hand side of
\eqref{eq:near-euclidean-counting} is at most
\(C_\epsilon s^4\log(2s)\). Since \(N\ge\exp(c_0n)\), it follows that
\(s\ge\exp(c_\epsilon n)\) after reducing the positive constant and
increasing \(n_\epsilon\). Consequently at least one \(K_S\) has the
asserted approximation lower bound.

The norm inequalities corresponding to
\eqref{eq:near-euclidean-sandwich} are
\[
 \|x\|_2\le\|x\|_K\le(1+\epsilon)\|x\|_2.
\]
Hilbert-space martingale orthogonality gives
\(M_2(K)\le1+\epsilon\). The same two inequalities survive restriction
to a subspace and passage to a quotient, using the induced Euclidean
quotient norm. Hence every Banach subquotient is
\((1+\epsilon)\)-Euclidean. An inscribed or circumscribed comparison
ellipsoid, and then the same argument for the dual, gives the asserted
volume bounds.

Finally,
\[
 B_2^n\subset K^\circ\subset(1+\epsilon)B_2^n,
 \qquad
 \|y-z\|_{K^\circ}\le\|y-z\|_2.
\]
The Euclidean quadratic identity yields, for \(0\le\lambda\le1\),
\[
 \begin{split}
 F(\lambda y+(1-\lambda)z)
 &=
 \lambda F(y)+(1-\lambda)F(z)
 -\frac{\lambda(1-\lambda)}2\|y-z\|_2^2\\
 &\le
 \lambda F(y)+(1-\lambda)F(z)
 -\frac{\lambda(1-\lambda)}2\|y-z\|_{K^\circ}^2.
 \end{split}
\]
The range bound follows from \(K^\circ\subset(1+\epsilon)B_2^n\).
\end{proof}

\begin{corollary}[Any fixed approximation factor]
\label{cor:fixed-distortion-obstruction}
For every fixed \(D\ge1\), there are constants \(c_D>0\), \(n_D\) and,
for every \(n\ge n_D\), a symmetric polytope \(K_n\) with
\[
 (2D)^{-1}B_2^n\subset K_n\subset B_2^n
\]
such that every real or complex semidefinite lift with image between
\(K_n\) and \(D K_n\) has size at least \(\exp(c_Dn)\).
These spaces have \(M_2\le2D\), every Banach subquotient is
\(2D\)-Euclidean, and the quadratic regularizer on the polar is
\(1\)-strongly convex with range at most \(2D^2\).
\end{corollary}

\begin{proof}
In the preceding construction take
\[
 r_0=\frac1{2D},\qquad r_1=\frac3{4D},\qquad
 \delta=1-Dr_1=\frac14.
\]
The sign-vector construction gives
\(N\ge\exp(cn/D^2)\) for sufficiently large \(n\), and the same packing
argument proves the lift lower bound. The norm and regularizer
conclusions follow from the displayed Euclidean sandwich exactly as
in Theorem~\ref{thm:near-euclidean-obstruction}.
\end{proof}

In particular, a polynomial upper bound for fixed-factor
semidefinite approximation cannot follow solely from uniform bounds
on martingale type, the range and strong convexity of a dual
regularizer, or the Euclidean distortion of every Banach subquotient.
The obstruction persists when all these constants are arbitrarily
close to their Euclidean values, provided the required approximation
factor is closer to one. A converse to the entropy construction must
therefore retain information about realization or factorization of
the support function in addition to the sequential norm geometry.

\section{Further questions}\label{sec:questions}

The logarithmic profile leaves exact polynomial factors open. In
particular, the smallest asymmetry among exact lifts of prescribed
linear size is not determined by Theorem~\ref{main:profile}.

A second question concerns a single large matrix block.
Let $s_*(d,D,a)$ be the least LMI size of a distortion-$D$ lift of the
real $d\times d$ nuclear-norm ball with feasible-set asymmetry at most
$a$.
\begin{question}\label{q:nuclear}
Does
\[
 \log s_*(d,D,a)\asymp\log(1+d)+\frac d{aD^2}
\]
hold uniformly for $a,D\ge1$?
\end{question}
Corollary~\ref{cor:nuclear} gives the lower exponential scale.
The central exact endpoint has size $2^d$, the ordinary lift has size
$2d$ and asymmetry $2d-1$, and Frobenius approximation gives a
polynomial-size central lift at distortion $\sqrt d$.
Corollary~\ref{cor:full-nuclear-approximation} now gives a polynomial-size
construction throughout $aD^2\asymp d$. The lower bound requires
$aD^2=\Omega(d/\log d)$ for polynomial size. Closing this logarithmic
gap would settle the polynomial-size threshold in the question.
Proposition~\ref{prop:quadratic-weight-obstruction} shows that the
improvement requires a representation beyond independent PSD weights.

Theorem~\ref{thm:near-euclidean-obstruction} settles the geometric
converse question negatively even with uniform control of every Banach
subquotient. A characterization of approximate lift size must retain
additional information about a support-function factorization or its
realization. Identifying a necessary and sufficient quantitative
condition remains open.

Finally, the entropy regularizer is defined by a finite-dimensional
convex minimization over a dual slice. Quantitative algorithms for
evaluating it from a supplied lift, and direct uses of its geometry in
rounding, are natural next problems.

\end{document}